\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[left=27mm,right=27mm,top=26mm,bottom=26mm,headheight=15pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage{xcolor,microtype,fancyhdr,titlesec,booktabs,tabularx,array,needspace}
\usepackage[unicode,colorlinks,bookmarksopen]{hyperref}
\definecolor{navy}{HTML}{15334B}
\definecolor{teal}{HTML}{006961}
\definecolor{slate}{HTML}{506678}
\hypersetup{linkcolor=teal,urlcolor=teal,citecolor=teal,pdfauthor={Adam Henriksson},pdftitle={An exact series and geometric error bounds for symmetric rendezvous on complete graphs}}
\newcommand{\running}{Symmetric rendezvous on complete graphs}
\fancypagestyle{first}{\fancyhead{}}
\titleformat{\section}{\normalfont\large\sffamily\bfseries\color{navy}}{\color{teal}\thesection}{.68em}{}
\titlespacing*{\section}{0pt}{11pt plus 3pt minus 1pt}{5pt}
\titleformat{\subsection}{\normalfont\normalsize\sffamily\bfseries\color{teal}}{}{0pt}{}
\titlespacing*{\subsection}{0pt}{8pt}{2pt}
\newcommand{\lead}[1]{\par\needspace{3\baselineskip}\textbf{\color{navy}#1.}\enspace}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\one}{\mathbf{1}}

\newcommand{\Doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\proofmap}[1]{\par\begingroup\small\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.415\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule\textbf{Result}&\textbf{Lean declaration}\\\midrule
#1\bottomrule
\end{tabularx}\par\endgroup}

\begin{document}
\setlength{\abovedisplayskip}{5pt plus 2pt minus 1pt}
\setlength{\belowdisplayskip}{5pt plus 2pt minus 1pt}
\setlength{\abovedisplayshortskip}{2pt}
\setlength{\belowdisplayshortskip}{4pt}
\thispagestyle{first}
{\sffamily\small\color{slate}Preprint\quad $\cdot$\quad 8 December 2026\hfill Revised 26 December 2026\par}
\vspace{12pt}
{\sffamily\bfseries\fontsize{19}{23}\selectfont\color{navy}An exact series and geometric error bounds\\for symmetric rendezvous on complete graphs\par}
\vspace{3pt}
{\sffamily\large\color{navy}Adam Henriksson\par}
\vspace{7pt}
{\small\textbf{Abstract.}
Two players start at distinct vertices of the complete graph on $n\ge2$ vertices.
They have no common labelling and must use the same randomized rule.
Let $B_t$ be the least expected meeting time when the cost is capped at $t$,
with $B_0=0$. We show that the optimal mean $R_n$ is the sum of the
nonnegative rational increments $\Delta_t=B_t-B_{t-1}$. Each increment
can be computed by solving finitely many linear systems. After $t$ terms
the error is at most $(n-1)\Delta_t$, which is at most $n(1-1/n)^t$.
Both bounds are sharp for $n=2$. A single rule attains the infimum
for every pair of distinct starting vertices. We give a criterion for
optimality and construct finite initial plans with arbitrarily small
excess cost. The main results have been formalized in Lean~4.
This preprint has not undergone peer review.\par}

\section{Introduction}

Two people have lost each other in a town with $n$ caf\'es. They cannot
communicate and have no common names for the caf\'es. At each positive
integer time they can stay where they are or visit any other caf\'e.
How soon can they meet if they have to follow the same instructions?

Each player labels the starting location $0$ and assigns the labels
$1,\ldots,n-1$ to the other locations by an independent uniform
bijection. The labellings are fixed throughout the game. The players
start at different locations at time zero. They use independent private
randomness and the same rule $f$, which can depend on the entire
history of their own visits. With $\tau$ the first meeting time and
$\tau=\infty$ if they never meet, put
\[
 R_n=\inf_f\EE_f\tau,\qquad B_t=\inf_f\EE_f\min(\tau,t)
 \quad(t=0,1,\ldots).
\]

Alpern describes the origins of the problem in \cite{r1}. The case of four
locations is known as the Mozart Caf\'e problem \cite{r2}. Anderson and
Weber \cite{r3} proposed a strategy in which each player repeatedly
chooses between waiting at home and touring the other locations in
random order. They proved its optimality for $n=2$, with $R_2=2$.
Weber \cite{r14} obtained $R_3=5/2$ by minimizing the truncated costs
for every horizon. He also found a better strategy for $n=4$ \cite{r13}.
Cembrano, Fischer and Klimm \cite{r6} improved on the Anderson--Weber
strategy for every $n\ge4$.

Truncation also gives lower bounds. Fan \cite{r9} used semidefinite
programming, and Han, Du, Vera and Zuluaga \cite{r10} studied the
corresponding problem on the line. Bonamy, Pilipczuk, Sereni and
Weber \cite{r5} used an $n$-round game to improve the asymptotic
lower bound $n/2$ by a fixed positive fraction of $n$.

For four locations, Du \cite[Theorem~13.1]{r8} gave a truncation bound
of order $1/t$. Long \cite{r15} obtained a geometric bound in this
case and observed that the truncated minima are rational. For distinct
starting locations his $L_h$ equals $B_{h+1}$. With a uniform continuation
of mean four, his estimate gives $R_4-B_t\le3(B_t-B_{t-1})$ for $t\ge2$.
Here we bound the successive increments themselves for every $n\ge2$.

\lead{Theorem 1}
Let $q=1-1/n$ and $\Delta_t=B_t-B_{t-1}$ for $t\ge1$. The finite
rule \eqref{eq:rule} computes $B_t$ over the rationals. We have
\begin{equation}\label{eq:main}
 R_n=\sum_{t=1}^{\infty}\Delta_t,\qquad
 0\le R_n-B_t\le (n-1)\Delta_t\le n q^t .
\end{equation}
Moreover $\Delta_1=1$ and $0\le\Delta_{t+1}\le q\Delta_t$.
One rule attains $R_n$ for every pair of distinct starting vertices.
For each $t\ge1$ a rational distribution on the first $t-1$ visits
followed by independent uniform visits gives a mean of at most
$B_t+(n-1)\Delta_t$.

The key observation is that appending one uniform visit to a plan
multiplies its probability of continued failure by $q$. We apply this
observation to a minimizer at each horizon. The minimizers need not be
consistent with one another, so a separate compactness argument is
needed to obtain a single optimal rule.

\section{Strategies as distributions on words}

Write $L=\{0,\ldots,n-1\}$. As in \cite{r14,r5}, we separate the
random labellings from the random choices of visits. Give the
physical locations names so that the homes are $0$ and $h\ne0$.
Let $A$ and $B$ send local labels to physical locations for the
first and second players, respectively. Thus $A(0)=0$ and $B(0)=h$.
The relative permutation is
\[
 \pi=A^{-1}B\in\mathcal D_n=\{\sigma\in S_n:\sigma(0)\ne0\}.
\]
For each $\pi\in\mathcal D_n$ there are exactly $(n-2)!$ choices of
$A$ satisfying $A(0)=0$ and $A(\pi(0))=h$. Then $B=A\pi$ is forced.
Hence $\pi$ is uniform on $\mathcal D_n$ for every $h\ne0$.
It is the same permutation at every visit. Conditioning on a miss
can therefore change the distribution of later observations.

Let $W_k=L^k$, with $W_0$ consisting of the empty word. Imagine that
both players keep choosing visits even after a meeting, always using the
rule for a continuing game. Their intended words are independent and
identically distributed, independently of the labellings. The actual
game ends at the first coincidence. Before then a player's information
about the other player consists only of the fact that play continues.

Let $p_k(u)$ denote the probability of the intended word $u\in W_k$.
The distribution $f_k(u)$ of the next letter gives
\begin{equation}\label{eq:law}
 p_0(\varnothing)=1,\qquad p_{k+1}(ua)=p_k(u)f_k(u)(a),\qquad
 \sum_{a\in L}p_{k+1}(ua)=p_k(u).
\end{equation}
Conversely, from any consistent family of probability vectors define
$f_k(u)(a)=p_{k+1}(ua)/p_k(u)$ if $p_k(u)>0$, and $f_k(u)(a)=1/n$
otherwise. In the latter case all extensions have probability zero.
This also accounts for private randomness retained across visits,
by taking conditional distributions of intended words.

For $u,v\in W_k$ let $S_k(u,v)$ be the chance of no meeting during
these visits, conditional on the intended words. Then
\[
 S_k(u,v)=\frac{1}{|\mathcal D_n|}
 \sum_{\pi\in\mathcal D_n}\prod_{i=1}^{k}\one_{\{u_i\ne\pi(v_i)\}} .
\]
Inversion of $\pi$ interchanges $u$ and $v$, so $S_k$ is symmetric.
Define rational symmetric matrices by
\begin{equation}\label{eq:kernel}
 K_0=(1),\qquad K_{k+1}(ua,vb)=K_k(u,v)+S_{k+1}(ua,vb).
\end{equation}
Writing $G_{k+1}(p)=p_k^{\mathsf T}K_kp_k$, the marginal identities
and the tail sum formula give
\[
 G_{k+1}(p)=\sum_{j=0}^k p_j^{\mathsf T}S_jp_j
 =\sum_{j=0}^k\PP_f(\tau>j)=\EE_f\min(\tau,k+1).
\]
Thus $G_t$ needs only the first $t-1$ visits. If they all miss, the
last unit of cost is due irrespective of the next choice.

\section{Computing the truncated minimum}

Fix $t\ge1$ and set $W=W_{t-1}$ and $K=K_{t-1}$. Minimizing $x^{\mathsf T}Kx$
over probability vectors on $W$ is a standard quadratic optimization
problem \cite{r4}. The form can fail to be convex even on the simplex.
For $n=3$ and $t=3$, the vector $d$ with entries $(1,-1,-1,1)$ on the
words $(00,01,10,12)$ and zero elsewhere has sum zero and
$d^{\mathsf T}K_2d=-1/2$, by \eqref{eq:kernel}.

For each $I\subseteq W$ solve the square system in $\lambda$ and $x$
\begin{equation}\label{eq:linear}
 \sum_{u\in W}x_u=1,\qquad (Kx)_u=\lambda\ (u\in I),\qquad
 x_u=0\ (u\notin I).
\end{equation}
Retain the system if it is nonsingular and its solution satisfies
$x_u>0$ for every $u\in I$. The rule is
\begin{equation}\label{eq:rule}
 B_t=\min\{\lambda:\text{the system for }I\text{ is retained}\}.
\end{equation}
Eliminating the coordinates outside $I$ gives the equivalent system
\[
 \begin{pmatrix}0&\one^{\mathsf T}\\-\one&K_{II}\end{pmatrix}
 \binom{\lambda}{x_I}=\binom{1}{0}.
\]
The empty support yields a singular matrix. Every singleton is retained.
All operations, including the comparisons, use rational numbers.
We keep distinct words even when they differ only by a permutation of
the nonzero labels.

For example, with $n=2$ and $t=2$, the words are $0$ and $1$. A miss
occurs if both stay or both move. Hence
$K_1=\left(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\right)$.
The singleton supports cost $2$. On the full support
$2x_0+x_1=x_0+2x_1$ gives $x_0=x_1=1/2$ and $B_2=3/2$.

\lead{Lemma}
For any nonempty finite $W$ and symmetric rational matrix $K$, the
rule \eqref{eq:linear}--\eqref{eq:rule} gives the minimum over the
real probability simplex, with a rational minimizer.

\begin{proof}
Every retained solution is feasible and $x^{\mathsf T}Kx=\lambda$
by multiplying the equations on $I$ by $x_u$ and summing.
Compactness gives a minimizer $x$. Choose one with smallest support
$I$ and put $c=x^{\mathsf T}Kx$. For any probability vector $y$ and
$x_s=x+s(y-x)$, $0\le s\le1$, we have
\[
 0\le x_s^{\mathsf T}Kx_s-c
 =2s(y^{\mathsf T}Kx-c)+s^2(y-x)^{\mathsf T}K(y-x).
\]
Dividing by $s>0$ and sending $s$ to zero gives $y^{\mathsf T}Kx\ge c$.
Taking the point masses for $y$ shows that every entry of $Kx$ is
at least $c$. Their $x$-weighted mean is $c$, so equality holds on $I$.

Let $(a,d)$ solve the homogeneous system. Then $d$ is supported on
$I$, $\sum_u d_u=0$ and $(Kd)_u=a$ on $I$. By symmetry,
\[
 a=x^{\mathsf T}Kd=d^{\mathsf T}Kx=c\sum_u d_u=0.
\]
If $d\ne0$ then some $d_u<0$. Put $s=\min_{d_u<0}x_u/(-d_u)>0$.
Now $x+sd$ lies in the simplex and has smaller support, with the
same cost because $x^{\mathsf T}Kd=d^{\mathsf T}Kd=0$. This
contradiction proves nonsingularity. The unique solution $(c,x)$
is rational and is retained.
\end{proof}

Every distribution on $W_{t-1}$ extends to a strategy by taking the
shorter marginals, appending independent uniform visits and using
\eqref{eq:law}. The lemma therefore proves \eqref{eq:rule} for the game.

\section{Contraction and the error bound}

Fix $t\ge1$. Let $x$ attain $B_t$ and put
$s=x^{\mathsf T}S_{t-1}x$. For $t>1$, deleting the last letter
gives a distribution for horizon $t-1$ with cost $B_t-s$. Thus
$B_{t-1}\le B_t-s$, so $0\le s\le\Delta_t$. For $t=1$ the same
conclusion holds with $s=1$ and $B_0=0$.

Append an independent uniform visit to each player's word, giving $ua$
probability $x_u/n$. Conditional on both previous words, the relative
permutation and the other player's new visit, exactly $n-1$ of the $n$
choices miss. The new survival probability is $qs$. Since the extended
plan is feasible at horizon $t+1$ and $B_t$ is nondecreasing,
\begin{equation}\label{eq:contract}
 0\le\Delta_{t+1}\le qs\le q\Delta_t,\qquad
 0\le\Delta_t\le q^{t-1},
\end{equation}
where the last estimate uses $\Delta_1=1$. Put $U_t=B_t+(n-1)\Delta_t$.
Then $U_{t+1}-U_t=n\Delta_{t+1}-(n-1)\Delta_t\le0$.
The nested intervals $[B_t,U_t]$ start at $[1,n]$ and their lengths
tend to zero. Their common point $V$ satisfies
\begin{equation}\label{eq:remainder}
 V=\sup_t B_t=\sum_{t\ge1}\Delta_t,\qquad
 0\le V-B_t\le(n-1)\Delta_t\le nq^t .
\end{equation}

\section{Attainment and approximation}

Let $\mathcal P$ be the set of consistent families in \eqref{eq:law}.
The marginal identities make it a closed subset of a product of
finite-dimensional probability simplices. It is therefore compact
in the product topology. Each $G_t$ is continuous on $\mathcal P$,
and $G_t(p)$ increases with $t$. For the rule associated with $p$,
\[
 \EE_f\tau=\lim_{t\to\infty}G_t(p)
 =\sum_{j=0}^\infty p_j^{\mathsf T}S_jp_j ,
\]
where the value may be infinite. Since $G_t(p)\ge B_t$ for each $t$,
every mean is at least $V$.

The closed sets $F_t=\{p\in\mathcal P:G_t(p)\le V\}$ are nested.
Each is nonempty because a minimizing vector for horizon $t$ extends
to a consistent family. A point $p$ in their intersection satisfies
$B_t\le G_t(p)\le V$ for all $t$, whence $G_t(p)\to V$. The resulting
rule works for every $h\ne0$, since the law of the relative permutation
does not depend on $h$. This proves $R_n=V$ and \eqref{eq:main}.

\subsection*{Nearly optimal strategies}
For a constructive approximation, independently draw words from a
rational minimizer at horizon $t$. Follow the words for $t-1$ visits
and then make independent uniform visits. After $j$ such visits the
probability of no meeting is $sq^j$. Conditional on reaching the
uniform phase, the mean remaining time is $1/(1-q)=n$. The capped
cost already includes its first unit, so the resulting mean is
\[
 B_t+(n-1)s\le B_t+(n-1)\Delta_t=U_t .
\]
This completes the proof of Theorem~1. To obtain a mean strictly below
$R_n+\varepsilon$, stop as soon as $(n-1)\Delta_t<\varepsilon$.
This occurs no later than the first $t$ with $nq^t<\varepsilon$.

\lead{Theorem 2}
A consistent family $p$ is optimal if and only if
\begin{equation}\label{eq:optimal}
 G_t(p)\le U_t\quad\text{for every }t\ge1.
\end{equation}
\begin{proof}
For an optimal $p$, $G_t(p)\le R_n\le U_t$. Conversely,
\eqref{eq:optimal} places $G_t(p)$ between $B_t$ and $U_t$, both
of which converge to $R_n$.
\end{proof}

\section{The probability of meeting}

Write $a_j=\PP_f(\tau>j)=p_j^{\mathsf T}S_jp_j$. One more miss can
only decrease the survival indicator. Summing over the last letters
in \eqref{eq:law} gives $a_{j+1}\le a_j$. Thus $m_j=a_{j-1}-a_j$ for
$j\ge1$ is nonnegative and equals the probability of first meeting
at time $j$. These probabilities sum to $1-\lim_j a_j$. The remaining
mass $\lim_j a_j$ is the probability of never meeting. Telescoping gives
\[
 \sum_{j=1}^{t-1} j\,m_j+t\,a_{t-1}=\sum_{j=0}^{t-1} a_j=G_t(p).
\]
The probability $M_f(k)$ of meeting by time $k$ equals $1-a_k$, even
for strategies with infinite mean. Under independent uniform visits,
$a_k=q^k$ and $M_f(k)\to1$. That strategy has mean $n$. More generally,
a finite mean implies $\sum_j a_j<\infty$ and hence $a_j\to0$. In
particular, the optimal strategy of Section~5 meets almost surely.
Maximizing $M_f(k)$ for a fixed finite $k$ is a different objective
studied by Dani, Hayes, Moore and Russell \cite{r7}.

\section{Two and three locations}

For $n=2$ the only relative permutation exchanges the two labels.
Both players miss for $k$ visits precisely when their words agree.
For a distribution $x$ on $W_k$ the probability of this event is
$\sum_{u\in W_k}x_u^2\ge 2^{-k}$ by Cauchy--Schwarz. Uniform visits
attain equality simultaneously at every $k$. Consequently
\[
 \Delta_t=2^{1-t},\qquad B_t=2(1-2^{-t}),\qquad R_2=2 .
\]
The first four partial sums are $1,3/2,7/4,15/8$. The remaining error
$2^{1-t}$ equals both upper bounds in \eqref{eq:main}. The value
$R_2=2$ is due to Anderson and Weber \cite{r3}.

For $n=3$, Weber's truncated minima \cite{r14} give, in our notation,
\[
 \Delta_{2j}=2\cdot 3^{-j},\qquad
 \Delta_{2j+1}=3^{-j}\quad (j\ge1),\qquad R_3=\tfrac52 .
\]
Starting from $\Delta_1=1$, the successive ratios alternate between
$2/3$ and $1/2$. Thus the contraction inequality is sharp at every
other step for three locations as well.

\section{Concluding remarks}

The series determines $R_n$ to any prescribed accuracy. The optimality
criterion requires all horizons, and the compactness argument does not
specify an optimal rule for general $n$. The finite search grows quickly.
The matrix $K_{t-1}$ has $n^{t-1}$ rows, so for $n=4$ the enumeration
already visits $2^{16}$ supports at $t=3$ and $2^{64}$ at $t=4$.

The proof of the error bound does not require enumeration. Relabelling
the nonzero letters of one word leaves each survival probability
unchanged, since $\mathcal D_n$ is invariant under left and right
multiplication by permutations fixing $0$. Thus one can group words in
the same orbit. Lower bounds on $B_t$, for example by semidefinite
programming \cite{r9}, are also lower bounds on $R_n$.

\section*{Formal verification}
In Lean~4.19.0 \cite{r12} with Mathlib \cite{r11},
\code{SymmetricRendezvous.value\_theorem} identifies the series with
the least finite mean. Since uniform visits have finite mean, excluding
infinite means leaves the infimum unchanged. In this namespace,
\code{delta n k} is $\Delta_{k+1}$ and \code{kernel n 0} is $(1)$.
The explicit evaluation is formalized for $n=2$. The formula for
$n=3$ is due to Weber \cite{r14}.

\proofmap{
Relative permutation & \code{Labels.uniform\_relative}\\
Rules and word laws & \code{play\_nextVisit}, \code{policyTimes\_eq}\\
Quadratic minimum & \code{Quadratic.minimum\_spec}\\
Rational cost and continuation & \code{B\_rational\_min}, \code{tail\_extend}\\
Contraction and error & \code{delta\_contract}, \code{remainder}\\
Attainment and Theorem 2 & \code{limit\_attained}, \code{optimal\_iff}\\
Finite plans & \code{finite\_strategy}, \code{epsilon\_optimal}\\
First meeting & \code{firstHit\_law}, \code{firstHit\_truncation}\\
One rule for all homes & \code{optimal\_policy}\\
Two locations & \code{Two.delta\_eq}, \code{Two.value}\\
}

\par\needspace{5\baselineskip}
\begingroup\small
\textbf{Use of AI tools.} AI tools assisted with research, programming and writing. The main AI contributions
to the proof came from GPT-6.3 Astra. The author is responsible for the content.
\par\endgroup

\end{document}